\pdfoutput=1
\documentclass[11pt]{article}
\usepackage[hmargin=1in,vmargin=0.85in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!55!black,citecolor=blue!55!black,urlcolor=blue!55!black]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={Exponential boundary decay at almost every uniform field in the finite-range two-dimensional random-field Ising model},pdfauthor={Yan Ru Pei},pdfkeywords={random-field Ising model, boundary influence, finite-range interactions, disagreement percolation, exponential decay}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\dd}{\,\mathrm d}
\def\VersionDOI{10.5281/zenodo.24791606}

\title{Exponential boundary decay at almost every uniform field in the finite-range two-dimensional random-field Ising model}
\author{Yan Ru Pei\\[2pt]\small Independent researcher\\
\small ORCID \href{https://orcid.org/0000-0002-6999-3691}{0000-0002-6999-3691}}
\date{December 2026 (version 2)\ifx\VersionDOI\empty\else\\[3pt]\small\href{https://doi.org/\VersionDOI}{doi:\VersionDOI}\fi}

\begin{document}
\maketitle

\begin{abstract}
At each fixed positive temperature, we prove exponential decay of the disorder-averaged boundary influence in the two-dimensional random-field Ising model with arbitrary translation-invariant finite-range ferromagnetic interactions and iid real site fields, for Lebesgue-almost every uniform field. An integrated pressure identity gives control on a large fraction of logarithmic scales. Suppressing straight crossings on those scales forces macroscopic disagreement paths to be long. A finite-size annulus criterion then gives exponential decay. For Gaussian disorder at each fixed positive strength, a finite-volume field comparison also gives decay at every uniform field and every temperature, including zero, in a neighborhood of the nearest-neighbor interaction. This neighborhood includes interactions with both diagonal orientations. We give a separate temperature-uniform polynomial-in-width bound on the longitudinal decay length in Gaussian strips with prescribed common lateral pins.
\end{abstract}

\section{Introduction and results}

In a ferromagnet, the difference between the origin magnetizations under plus and minus boundary conditions measures how far the boundary can transmit its preference. Aizenman and Wehr proved rounding of the magnetization discontinuity by quenched disorder in two dimensions \cite{aw}. For iid Gaussian fields and finite-range ferromagnetic bonds, Aizenman and Peled obtained a power-law upper bound on this boundary influence \cite{ap}. Ding and Xia and Aizenman, Harel, and Peled proved exponential decay in the nearest-neighbor Gaussian model \cite{dx,ahp}. Dario, Harel, and Peled identify exponential decay in the Gaussian model with unrestricted finite-range bonds as an open problem \cite[Section 9]{dhp}.

We prove exponential decay for arbitrary translation-invariant finite-range ferromagnetic interactions at almost every value of the uniform field. The almost-everywhere qualification is in the deterministic field parameter, at each fixed positive temperature and fixed site-field law. The law may be atomic. The argument uses the disagreement representation and the tortuosity mechanism of \cite{ahp,ab}. The rectangle estimate uses a partition-function ratio and a deterministic separator \cite{ap,ahp}. Integrating over the uniform field gives control at enough scales for a finite-depth straight-run argument, even when interaction edges can cross in the plane. We also use the finite-size argument of \cite[Proposition 6.2]{ahp} on abstract finite-range graphs. Combined with a Gaussian field-shift comparison, it supplies a neighborhood of the nearest-neighbor interaction where the estimate holds at every uniform field and temperature.

\subsection{Model}

Let $J_{xy}=J_{yx}\geq0$ be translation invariant on $\Z^2$, with $J_{xx}=0$ and $J_{xy}=0$ for $\|x-y\|_\infty>R$, where $R\geq1$ is an integer. Put $J_\Sigma=\sum_yJ_{0y}$. Write $Q_n=[-n,n]^2\cap\Z^2$ and $S_n=Q_n\setminus Q_{n-R}$ for $n\geq R$. On the graph induced by $Q_n$ use the Hamiltonian
\[
H(\sigma)=-\sum_{\{x,y\}\subset Q_n}J_{xy}\sigma_x\sigma_y
-\sum_{x\in Q_n}(h+\eta_x)\sigma_x ,
\]
where the $\eta_x$ are iid real random variables and $h\in\R$. We pin the spins of $S_n$ all plus or all minus and use the Gibbs distribution at inverse temperature $\beta>0$. Terms involving pinned spins alone do not affect spin expectations. Define
\[
m(n;h)=\tfrac12\,\E_\eta\big[\langle\sigma_0\rangle_{Q_n}^{+}
-\langle\sigma_0\rangle_{Q_n}^{-}\big].
\]
We suppress $h$ when its value is fixed. For Gaussian fields at zero temperature, the expectations are the ground-state spins, which are almost surely unique for each fixed finite box and choice of pins. By ferromagnetic monotonicity and conditioning on a centered shell, $m(n;h)$ is nonincreasing in $n$.

\begin{theorem}[Almost every uniform field]\label{th:ae}
Fix the interaction, the iid site-field law, and $0<\beta<\infty$. For every $h$ satisfying
\begin{equation}\label{eq:criterion}
\liminf_{S\to\infty}\frac1S\int_{\log(2R+2)}^S
e^t m(\lfloor e^t\rfloor;h)\dd t<\infty ,
\end{equation}
there are $c,C>0$ such that $m(n;h)\leq C e^{-cn}$ for all $n\geq R$. Condition \eqref{eq:criterion} holds for Lebesgue-almost every $h$.
\end{theorem}

\begin{theorem}[Stability near nearest neighbors]\label{th:weak}
Fix $R$, a reference interaction $J^{(0)}$ of strength $J_0>0$ on each horizontal and vertical nearest-neighbor bond of the square lattice, and iid $N(0,\varepsilon^2)$ fields with $\varepsilon>0$. There is an integer $L\geq R$, depending only on $J_0,R,\varepsilon$, such that the following holds. For every ferromagnetic $J$ of range at most $R$ with
\[
\Delta:=\sup_x\sum_y|J_{xy}-J^{(0)}_{xy}|
\leq \frac{\varepsilon 16^{-16}}{8RL(2L+1)},
\]
we have $m(n;h)\leq 256\exp[-(\log 2)n/(2L)]$ for all $n\geq R$, all $h\in\R$, and all temperatures $T\geq0$. In particular, one may add sufficiently weak positive bonds along both diagonals of every unit square.
\end{theorem}

Theorem~\ref{th:ae} imposes no restriction on the strengths of the finite-range bonds, but its exceptional set may depend on $\beta$, the interaction, and the site-field law. Theorem~\ref{th:weak} fixes the disorder strength before selecting the perturbation radius. Sections~\ref{sec:coarse}--\ref{sec:few} prove Theorem~\ref{th:ae}, and Section~\ref{sec:gaussian} proves Theorem~\ref{th:weak}. The strip estimate in Section~\ref{sec:strip} uses the same pressure identity.

\section{Disagreement paths and finite-size criteria}\label{sec:coarse}

\subsection{The lifted representation}

We record the Aizenman--Harel--Peled construction \cite[Sections 2--3]{ahp} on an abstract finite graph. Put a distinct auxiliary vertex at the midpoint of each bond $e=\{x,y\}$. Given the two endpoint spins, the midpoint value is $(\sigma_x+\sigma_y)/2$ with probability $p_e=1-e^{-2\beta J_{xy}}$ and zero otherwise, independently across edges. Equivalently, each incidence has weight $\sqrt{p_e}$ when the midpoint and endpoint agree and are nonzero, $\sqrt{1-p_e}$ when the midpoint is zero, and zero otherwise. Summing the product of the two incidence weights over the midpoint gives $e^{-\beta J_{xy}}e^{\beta J_{xy}\sigma_x\sigma_y}$. This recovers the usual Ising measure. Crossing bonds have distinct auxiliary vertices.

Use two independent lifted copies at fixed fields. A \emph{positive disagreement} is a vertex or midpoint where the first copy exceeds the second. The sign of a nonzero difference is constant along any component of lifted disagreements, by the incidence constraints. For a set $A$ pinned plus in the first copy and minus in the second,
\begin{equation}\label{eq:swap}
\PP_\eta(x\leftrightarrow A\text{ by positive disagreements})
=\tfrac12(\langle\sigma_x\rangle^{+}-\langle\sigma_x\rangle^{-}).
\end{equation}
Here any other pins are common to both copies. To see the identity, swap the copies on any disagreement component not meeting $A$. This preserves product weight, since the two copies agree at its exterior neighbors, and cancels the contribution from a difference at $x$ in such a component. A component meeting $A$ contributes $+2$ to the spin difference at each original vertex. Common pins cannot belong to a disagreement component.

The midpoint construction is increasing in its endpoint spins under common auxiliary uniforms. Thus each positive-crossing event is increasing in the first copy and decreasing in the second, and its probability is maximized by extremal pins. For separated comparison boxes, first condition on the fields and on the original spins outside their free interiors in each copy. The conditional interior laws and the internal midpoint laws factor across boxes. After bounding each conditional crossing probability by that with extremal pins, the resulting upper bounds are functions of disjoint field sets. Their product therefore factors after field averaging. This order of conditioning will also apply to annuli and strips.

\subsection{Two finite-size criteria}

For $N\geq 2R+2$ let $p_N(h)$ be the averaged probability of a positive-disagreement path between the two width-$R$ collars in $Q_{6N}\setminus Q_{N-1}$, with both collars plus in the first copy and minus in the second.

\begin{lemma}[Finite-size criteria]\label{lem:seed}
At a fixed positive temperature, if $p_N(h)\leq16^{-256}$ at some $N\geq2R+2$, then $m(n;h)\leq C e^{-cn}$ for all $n\geq R$. Also, if $4RLm(L;h)\leq16^{-16}$ at some integer $L\geq R$, then
\begin{equation}\label{eq:explicitseed}
m(n;h)\leq256\exp[-(\log2)n/(2L)] \qquad(n\geq R).
\end{equation}
\end{lemma}

\begin{proof}
For the first test tile the lattice by $Nz+\{0,\ldots,N-1\}^2$, $z\in\Z^2$. Associate to a tile the annulus of inner radius $N$ and outer radius $6N$ centered at $Nz$. A simple lifted path from the origin to the global collar induces a walk on the tiles, with consecutive tile indices at sup-norm distance at most one. Before exiting the middle half of the global box it visits a sequence whose loop erasure has length at least a constant times $n/N$, provided $n$ is sufficiently large relative to $N$. Every visited tile in this initial portion has a crossing of its associated annulus because the path continues from inside its inner box to outside the outer box. The width-$R$ collars prevent a bond from skipping a collar. Color tile indices modulo 16 in both coordinates. At least $(k+1)/256$ vertices of any $k$-step simple prefix have one color, and their annuli are more than $R$ apart. A fixed prefix therefore has probability at most $p_N^{(k+1)/256}$. There are at most $8^k$ prefixes. The union bound and \eqref{eq:swap} give the first assertion.

For the second test use tiles of side $L$. A path exiting one of the central tiles uses a vertex $x$ in its inner rim of width $R$, which has at most $4RL$ sites. The path gives a positive-disagreement connection from $x$ to the shell of $x+Q_L$. For tiles of one color modulo 4 the boxes centered at any choices of such exit sites are more than $R$ apart. Their local probabilities factor as upper bounds after conditioning, and the union bound over the exit sites gives $(4RLm(L))^s$ for $s$ specified tiles of that color.

For $n\geq16L$, stop the tile walk at its first index of sup norm $k=\lfloor n/(2L)\rfloor$ and take the first $k$ steps after loop erasure. All associated boxes lie within $Q_{n-R}$, and the original path ends outside each of them. Counting the prefixes and taking a color with at least $(k+1)/16$ tiles gives probability at most $8^k(16^{-16})^{(k+1)/16}\leq2^{-k}$. This and $m\leq1$ for $n<16L$ give \eqref{eq:explicitseed}.
\end{proof}

\section{Integrated pressure and short rectangle crossings}\label{sec:pressure}

\subsection{The field integral}

Let $I$ be the free sites in a finite graph, and compare plus and minus pins on a specified set of boundary vertices. Other pins may be common. Drop every term involving only pinned sites. Write $P_\pm(h)=\beta^{-1}\log Z_\pm(h)$, and let $B$ be the total weight of bonds from free sites to the changed pins. At fixed fields,
\begin{equation}\label{eq:pressure}
\int_\R\sum_{x\in I}\tfrac12(\langle\sigma_x\rangle_+
-\langle\sigma_x\rangle_-)\dd h=2B.
\end{equation}
Indeed, the integrand is half the derivative of $P_+-P_-$ and is nonnegative. At $h=\pm\infty$ the free spins become constant, and the pressure difference tends to $\pm 2B$. This is the global-shift counterpart of the local field integration used for surface tension in \cite[Theorem 3.2]{ap}.

For $Q_L$ with shell pins, $B=O_{J,R}(L)$. The averaged influence at each free site $x$ dominates $m(2L+R;h)$ by comparing with the model in $x+Q_{2L+R}$ and conditioning on the spins on $S_L$. Sum over the free sites in \eqref{eq:pressure}, average using Tonelli's theorem, and use domain monotonicity at intermediate radii to obtain
\begin{equation}\label{eq:integral}
\int_\R m(L;h)\dd h\leq C_0/L\qquad (L\geq 2R+2).
\end{equation}
Set $a(r)=r m(\lfloor r\rfloor;h)$ for $r\geq2R+2$ and $a(r)=0$ below that cutoff. The integral over $h$ of $S^{-1}\int_0^S a(e^t)\dd t$ is bounded uniformly in $S$. Fatou's lemma gives \eqref{eq:criterion} for almost every $h$. If \eqref{eq:criterion} holds, choose $K<\infty$ and $S_j\uparrow\infty$ with $\int_0^{S_j}a(e^t)\dd t\leq KS_j$. Monotonicity also gives
\begin{equation}\label{eq:boundatradius}
a(r)\leq (2/\log2)KS_j
\quad\text{if } r\geq4R+4,\quad \log r\leq S_j.
\end{equation}
This follows by restricting the integral to $[\log(r/2),\log r]$.

\subsection{A single rectangle test}

\begin{lemma}\label{lem:rectangle}
Test a lengthwise positive-disagreement crossing of a Euclidean $w$ by $20w$ rectangle under extremal shell pins in an axis-aligned box of sup-norm radius $30w+O(R)$ centered at the rectangle's center up to lattice rounding. There are $d\in(0,1)$ and $C_1<\infty$ such that, for all sufficiently large $w$ and every position and orientation, its probability is at most
\begin{equation}\label{eq:rectangle}
1-\exp[-C_1\beta w m(\lfloor d w\rfloor;h)].
\end{equation}
For tests with comparison boxes more than $R$ apart and lying in a larger graph's free region, the joint crossing probability is bounded by the product of the bounds \eqref{eq:rectangle}.
\end{lemma}

\begin{proof}
Enlarge each short side to include original vertices within distance $2R$, so a projected crossing whose endpoints occur within edges induces a connection between the enlarged sets. Pin each of these sets in the two copies to plus and minus respectively. Attractiveness bounds the original crossing by the connection with these added pins. Let $A$ be the first enlarged side together with the outer shell, and let $B$ be the second enlarged side. With signs for $A$ and $B$, respectively, put
\[
\mathcal T=\beta^{-1}\log\frac{Z_{++}Z_{--}}{Z_{+-}Z_{-+}}.
\]
In the extremal pair the quenched probability of disconnection is $e^{-\beta\mathcal T}$. Indeed, on disconnection swap all disagreement components meeting $B$. This preserves the product weight and bijects the event with the pair of laws with mixed pins. In that pair a disagreement path between $A$ and $B$ is impossible by the constant sign of the replica difference on a component \cite[Proposition 4.3]{ahp}.

Use a width-$R$ square separator around the second side, at radius $3w+O(R)$ about its midpoint. It has $O(Rw)$ vertices and stays at distance at least a constant times $w$ from the terminal sets. Given separator spins $\tau$, write $V_\pm(\tau)$ for the partition function on the $B$ side with the indicated $B$ pins. Assign terms wholly on the separator to the exterior factor, and put $f(\tau)=\beta^{-1}\log(V_+(\tau)/V_-(\tau))$. The Markov factorization gives $Z_{+-}/Z_{++}=\E_{++}e^{-\beta f}$ and $Z_{-+}/Z_{--}=\E_{--}e^{\beta f}$. Hence
\[
\mathcal T\leq \E_{++} f-\E_{--} f.
\]
Changing one separator spin changes $f$ by at most $4J_\Sigma$. In a monotone coupling of the two separator marginals, a spin differs with probability its half-magnetization difference. At a separator site this difference, averaged over the disorder, is bounded by $m(\lfloor dw\rfloor;h)$ by conditioning on a centered shell separated from the pins. Summing gives $\E_\eta\mathcal T\leq C_1 w m(\lfloor dw\rfloor;h)$. This deterministic separator argument extends the pressure comparison of \cite[Theorem 4.1]{ap}. Jensen's inequality gives \eqref{eq:rectangle}. The joint estimate follows by the disjoint-box comparison in Section~\ref{sec:coarse}.
\end{proof}

\section{Tortuosity on a sequence of scales}\label{sec:few}

Fix $h$ satisfying \eqref{eq:criterion}, and take $K,S_j$ as above. All constants in this section may depend on the fixed model and field. We apply the rectangle test at a majority of the levels in a finite hierarchy. The geometry below is a finite-depth version of the straight-run argument of Aizenman and Burchard \cite[Sections 5--6]{ab}.

\subsection{Choosing the test scales}

Fix $B_0>16K$ and set $\rho=1-\exp(-C_1\beta B_0/d)<1$. Take a large integer $M$, set $\gamma=M+1/4$, and use scales $r_i=r_0\gamma^{-i}$. The rectangles to be tested at level $i$ have width $w_i=A_0 r_i/\sqrt{\gamma}$ for a fixed geometric constant $A_0$ chosen below. A level is good if $a(dw_i)\leq B_0$. At a good level the bound in \eqref{eq:rectangle} is at most $\rho$.

Take $r_0=e^{S_j-\theta}$ with $0\leq\theta\leq\log\gamma$ and $n=\lfloor(S_j-\log r_{\min})/\log\gamma\rfloor-1$. Here $r_{\min}$ is fixed sufficiently large that the tests at all levels $0\leq i<n$ are above the lattice cutoffs. In particular $dw_i\geq2R+2$. When $\gamma>(d A_0)^2$ the tested radii satisfy $\log(dw_i)\leq S_j$. Averaging the number of bad levels over $\theta$ bounds it by
\[
\frac{1}{\log\gamma}\int_0^{S_j}\boldsymbol 1_{\{a(e^t)>B_0\}}\dd t
\leq \frac{KS_j}{B_0\log\gamma}.
\]
For large $j$ we may therefore choose $\theta$ with at most $n/8$ bad levels. The terminal scale $r_n$ stays bounded above and below by positive constants.

\subsection{From few straight runs to long paths}

Consider the projection of a positive-disagreement path in a region of diameter $O(r_0)$ at distance at least a constant times $r_0$ from all pins. If the path has endpoints at least $r_0$ apart, trim a root subarc at its first hit of the boundary of a radius-$r_0$ ball about its initial point. At level $i$, divide each subarc into full children by successive first hits of the spheres of radius $r_{i+1}$ about its cutpoints, and discard the last unfinished piece. The span of a subarc is the distance between its endpoints. Each full child has span $r_{i+1}$ and is contained in the ball of that radius about its initial point. There are at least $M$ children since otherwise the polygon through the cutpoints and the final endpoint has length at most $M r_{i+1}<r_i$.

Call a parent \emph{straight} when it has exactly $M$ children. Its polygon then has length at most $(M+1)r_{i+1}\leq r_i+r_i/\gamma$. The polygon lies in the ellipse with the parent endpoints as foci and sum of focal distances at most $r_i+r_i/\gamma$. Each subarc stays within $2r_{i+1}$ of the polygon. Hence a straight parent runs between its endpoints in a tube of width $O(r_i/\sqrt\gamma)$.

We now bound the probability that any depth-$n$ branch has at least $n/2$ straight parents. Round a point of its terminal subarc to a mesh of spacing $r_n$, giving a point $z$. There are at most $C_2\gamma^{2n}$ choices for $z$. Every ancestor at level $i$ is within distance $3r_i$ of $z$ because it contains the terminal subarc and lies in the radius-$r_i$ ball about its initial point. At each specified straight level round the parent endpoints to the mesh of spacing $r_i/\gamma$. There are at most $C_3\gamma^4$ choices of ordered endpoint pairs at that level given $z$. Rounding displaces the axis by $O(r_i/\gamma)$, which is smaller than the tube width. For a large enough fixed $A_0$, a straight parent crosses every width-$w_i$ rectangle placed on the middle part of the rounded axis with length interval in the middle eight tenths of the axis. This follows by stopping the projected path at the two bounding transverse sections while it remains in the tube.

Keep at least $c_1\sqrt\gamma$ of these length-$20w_i$ rectangles, spaced far enough along the axis that their comparison boxes are more than $R$ apart. Keep only boxes at distance at least $r_i/10$ from $z$. The discarded axial interval and the constant-width margins leave a positive fraction of the middle interval for large $\gamma$. Every finer-level test box lies within $C_4 r_i/\gamma$ of $z$, by the localization of its rounded endpoints. Thus the retained tests at different levels are more than $R$ apart, for large enough $\gamma$ and a large enough cutoff $r_{\min}$. All comparison boxes remain in the free region because their diameters are $O(r_0/\sqrt{\gamma})$ and the root lies in the buffered region. The counting and packing constants $C_2,C_3,C_4,c_1$ are independent of $M$.

A branch with at least $n/2$ straight parents has at least $3n/8$ good straight levels. For any fixed encoding by $z$, level subset, and rounded endpoints, use Lemma~\ref{lem:rectangle} on the selected good-level rectangles. Summing over encodings bounds the event probability by
\begin{equation}\label{eq:branch}
C_2\big(2C_3\gamma^6\rho^{(3/8)c_1\sqrt\gamma}\big)^n.
\end{equation}
Choose $M$ so large that the base is below one. Since $r_n$ is of constant order, this is $O(r_0^{-b})$ for some $b>0$.

On the complementary event, every branch has at least $n/2$ nonstraight parents. The product of the branching numbers along every branch is at least $[M(M+1)]^{n/2}$. Dividing a unit of mass equally at every split shows there are at least that many terminal subarcs. These are disjoint in the path parameter, and each has span $r_n$. Thus the root length is at least $r_0(\sqrt{M(M+1)}/\gamma)^n$. Because $\sqrt{M(M+1)}>\gamma$, this is at least $c_2 r_0^{1+\alpha}$ for some $\alpha>0$. This is a statement about lengths of projected paths. The lifted paths are still paths in the abstract interaction graph.

\subsection{The annulus seed}

For the selected sequence of $r_0$ take $N=\lceil4r_0\rceil$. Every path between the two pinned collars in the annulus defining $p_N$ crosses its central subannulus between sup radii $3N$ and $4N$. A subarc within this middle region gives a root of span $r_0$, buffered from the pins. Take a simple path in the lifted graph. Outside the event \eqref{eq:branch}, the central subarc uses at least $c_3N^{1+\alpha}$ distinct original vertices in the $O(R)$-enlargement of that subannulus, since each projected bond has length at most $\sqrt{2}R$.

Count original vertices in this enlargement positively connected to the outer collar. For each such connection a centered shell of radius proportional to $N$ is reached before the path leaves the free region. Its probability is bounded by $m(\lfloor c_4N\rfloor;h)$ by extremal pin comparison. Choose $c_4>0$ small enough that $\log(c_4N)\leq S_j$. Since $S_j=\log N+O_\gamma(1)$, \eqref{eq:boundatradius} gives expected mass $O(N\log N)$. Markov's inequality and \eqref{eq:branch} yield
\[
p_N(h)=O\big(N^{-b}+N^{-\alpha}\log N\big)
\]
along the selected sequence. The first test of Lemma~\ref{lem:seed} now proves Theorem~\ref{th:ae}.

\section{Gaussian perturbations of nearest-neighbor bonds}\label{sec:gaussian}

Work in $Q_L$ with the width-$R$ pins, and compare $J$ and $J^{(0)}$ at the same field realization. At a fixed spin configuration, changing the bonds changes each local effective field by at most $\Delta$, including bonds to pinned spins. The reference local fields are increasing in the surrounding spins, so ordered single-site heat-bath updates bracket the perturbed spin law by the reference laws at uniform fields $h-\Delta$ and $h+\Delta$. Apply the upper comparison with plus pins and the lower comparison with minus pins.

With $q=|Q_{L-R}|$ free Gaussian fields, the total variation distance for a shift $\pm\Delta$ is at most $\Delta\sqrt q/(2\varepsilon)$ by Pinsker's inequality and the Gaussian relative entropy. Since the spin takes values in $[-1,1]$, the two comparisons give
\[
m_J(L;h)\leq m_{J^{(0)}}(L;h)+\frac{\Delta(2L+1)}{\varepsilon}.
\]
The centered nearest-neighbor diamond of radius $L-R+1$ has its free interior in $Q_{L-R}$. By conditioning on the diamond shell, $m_{J^{(0)}}(L;h)$ is bounded by the diamond's influence, at most $C e^{-c(L-R+1)}$ uniformly in temperature and field by \cite[Theorem 1.1]{ahp}. Choose $L$ so this is at most $16^{-16}/(8RL)$. The bound on $\Delta$ makes the shift term at most the same value. The second test of Lemma~\ref{lem:seed} gives \eqref{eq:explicitseed} for all positive temperatures. Gaussian ground-state uniqueness in each finite volume gives the same bound at zero temperature by bounded convergence. This proves Theorem~\ref{th:weak}.

\section{Longitudinal decay in strips}\label{sec:strip}

\begin{proposition}\label{prop:strip}
In a strip of $W$ lattice sites in transverse width, fix common deterministic lateral pins. Pin both longitudinal ends plus in the first law and both minus in the second. Suppose the site fields are iid $N(0,\varepsilon^2)$ with $\varepsilon>0$, with arbitrary deterministic field offsets allowed. The averaged half-difference at a site at longitudinal distance $D$ from the nearer end is at most $C e^{-cD/s}$, where $C,c>0$ are absolute and
\[
s=\max\!\left(4R,\left\lceil64 R^4 J_\Sigma^2 W^3/\varepsilon^2\right\rceil\right).
\]
The bound holds uniformly in the uniform field, the prescribed common pins and offsets, and the temperature, including zero.
\end{proposition}

\begin{proof}
In a block of longitudinal length $s$, there are $sW$ free sites and the end-bond weight is at most $B=2RW J_\Sigma$. At positive temperature \eqref{eq:pressure} bounds the integral of the sum of the half-differences by $2B$ when shifting the free fields together. Condition on their Gaussian residuals after subtracting the spatial mean. The independent mean has density at most $\sqrt{sW}/(\varepsilon\sqrt{2\pi})$. The expected sum of half-differences is therefore at most $2B\sqrt{sW}/(\varepsilon\sqrt{2\pi})$, the same Gaussian-mean mechanism as in \cite[Theorem 4.2]{ahp}.

By \eqref{eq:swap} the sum is the expected number of free sites positively connected to either end. A longitudinal block crossing needs at least $s/(2R)$ such sites. Markov's inequality bounds its probability by $8R^2J_\Sigma W^{3/2}/(\varepsilon\sqrt{2\pi s})\leq1/2$. Choose block footprints separated by more than $R$, including their end collars. A path from the test site to an end crosses all intervening blocks. Take the portion from the last entry-collar visit before the first exit-collar visit in each block. The common lateral spins cannot participate in a positive-disagreement path. For each direction the probability is bounded by $2^{-k}$ for $k\geq c D/s-C$ consecutive tests in separated blocks, by the conditional product bound of Section~\ref{sec:coarse}. The two directions give the claimed bound. The positive-temperature constants pass to zero temperature as in Theorem~\ref{th:weak}.
\end{proof}

\section{The centered field}\label{sec:centered}

Let $\E_h$ denote expectation over $n$ independent $N(h,\varepsilon^2)$ free fields, where $\varepsilon>0$. For a nonnegative function $F$ of these fields that is invariant under simultaneous sign reversal, symmetrizing the Gaussian likelihood ratio gives
\[
\E_hF=e^{-nh^2/(2\varepsilon^2)}
\E_0\!\left[F\cosh\!\left(h\sum_x\eta_x/\varepsilon^2\right)\right]
\geq e^{-nh^2/(2\varepsilon^2)}\E_0F.
\]
For $F$ the quenched annulus crossing probability, the symmetry follows from spin reversal followed by replica exchange. If centered exponential decay fails at a fixed positive temperature, Lemma~\ref{lem:seed} and the bound $n\leq169N^2$ give
\[
p_N(h)>16^{-256}e^{-169N^2h^2/(2\varepsilon^2)}\qquad(N\geq2R+2).
\]
Thus $p_{N_j}(h_j)\to0$ on a sequence $N_j\to\infty$ with $|h_j|N_j/\varepsilon$ bounded would give exponential decay at zero field. The field-integrated estimate \eqref{eq:integral} supplies good scales for almost every fixed shift. It gives no estimate on the availability of a good scale within this shrinking field window. For Gaussian disorder and unrestricted finite-range bonds, exponential decay at zero field remains open at positive and zero temperature.

The next example shows that the field integral, together with the soft properties the proof uses, cannot by itself reach zero field. It is a synthetic observable of the fields, not a spin system, and so not a counterexample to the decay question; it isolates what those properties alone imply at $h=0$.

\begin{proposition}\label{prop:centered-obstruction}
Fix $\varepsilon>0$ and $\gamma\in(0,1)$. Let $A_1,A_2,\ldots$ be disjoint square annuli, $A_k$ in the centered box of radius $L_k=2^k$ with $|A_k|\asymp4^k$, and let $(\eta_x)$ be independent $N(0,\varepsilon^2)$ fields, shifted to $\eta_x+h$. There are $\{\pm1\}$-valued outputs $\sigma_k^+\ge\sigma_k^-$, functions of the shifted fields on $A_1\cup\dots\cup A_k$ and of independent auxiliary standard Gaussians, such that:
\begin{enumerate}
\item at fixed auxiliary noise, each output is nondecreasing in every field coordinate;
\item reversing the complete field vector maps $(\sigma_k^+,\sigma_k^-)$ to $(-\sigma_k^-,-\sigma_k^+)$ in distribution over the auxiliary noise;
\item the outputs are nested: $\sigma_{k+1}^+\le\sigma_k^+$ and $\sigma_{k+1}^-\ge\sigma_k^-$;
\item the half-gap averaged over the auxiliary noise, $F_k(h,\eta)$, is real analytic in $h$ and satisfies $\int_{\mathbb R}F_k(h,\eta)\,dh\le2b\varepsilon/\sqrt{|A_k|}=O(1/L_k)$ for every sample $\eta$, with $b=b(\gamma)$ below;
\item its disorder average is even in $h$, satisfies $\sup_h\E F_k(h,\cdot)=\E F_k(0,\cdot)=L_k^{-\gamma}$, and is $O(e^{-c_hL_k^2})$ at each fixed $h\ne0$.
\end{enumerate}
\end{proposition}

\begin{proof}
Put $Z_j(h)=\sum_{x\in A_j}(\eta_x+h)/(\varepsilon\sqrt{|A_j|})$, take independent standard Gaussians $G_j$ and a threshold $b>0$. Scan $j=1,\dots,k$ in increasing order; the first $j$ with $|Z_j+G_j|>b$ sets both outputs to the sign of $Z_j+G_j$, and if there is none, $\sigma_k^\pm=\pm1$. Increasing a field coordinate raises one $Z_j$, which can change annulus $j$ from a negative trigger to none or to a positive one, or from none to a positive one; each change can only raise the outputs, which gives (1). Adding an annulus can only lower $\sigma^+$ and raise $\sigma^-$, which gives (3), and (2) holds because $G\mapsto-G$ preserves the auxiliary law. The outputs differ exactly when no annulus triggers, so $F_k(h,\eta)=\prod_{j\le k}q(Z_j(h))$ with $q(t)=\mathbb P(|t+G_1|\le b)$, which is even and real analytic. Since $q\le1$ and $Z_k(h)$ is affine in $h$ with slope $\sqrt{|A_k|}/\varepsilon$, Tonelli gives $\int F_k\,dh\le\int q(Z_k(h))\,dh=(\varepsilon/\sqrt{|A_k|})\int q=2b\varepsilon/\sqrt{|A_k|}$, which is (4). Under the disorder the $Z_j(h)$ are independent $N(h\sqrt{|A_j|}/\varepsilon,1)$, so $\E F_k(h,\cdot)=\prod_{j\le k}\mathbb P(|N(h\sqrt{|A_j|}/\varepsilon,2)|\le b)$, which is even in $h$ and maximal at $h=0$, where it equals $\mathbb P(|N(0,2)|\le b)^k$. Choose $b$ with $\mathbb P(|N(0,2)|\le b)=2^{-\gamma}\in(1/2,1)$; then $\E F_k(0,\cdot)=2^{-\gamma k}=L_k^{-\gamma}$. At fixed $h\ne0$ the last factor alone is $\mathbb P(|N(h\sqrt{|A_k|}/\varepsilon,2)|\le b)=O(e^{-c_h4^k})$, which gives (5).
\end{proof}

So the field-integral bound, coordinatewise monotonicity, reversal symmetry, nesting, Gaussian analyticity and a uniform power bound are all compatible with an averaged half-gap of order $L_k^{-\gamma}$ in a field window of width $O(1/L_k)$ around $h=0$. Reaching zero field needs more of the spatial Gibbs structure than these properties.

\paragraph{Changes in version 2.} Proposition~\ref{prop:centered-obstruction} and the paragraph after it are new.

\paragraph{AI assistance.}
OpenAI language-model tools assisted in developing and checking the arguments and in drafting the manuscript under the author's direction. Anthropic's Claude prepared version~2 under the author's direction.


{\small
\begin{thebibliography}{9}
\setlength{\itemsep}{2pt}
\bibitem{ab} M. Aizenman and A. Burchard, \emph{H\"older regularity and dimension bounds for random curves}, Duke Math. J. \textbf{99} (1999), 419--453. \href{https://doi.org/10.1215/S0012-7094-99-09914-3}{DOI}, \href{https://arxiv.org/abs/math/9801027}{arXiv:math/9801027}.
\bibitem{ahp} M. Aizenman, M. Harel, and R. Peled, \emph{Exponential decay of correlations in the 2D random field Ising model}, J. Stat. Phys. \textbf{180} (2020), 304--331. \href{https://doi.org/10.1007/s10955-019-02401-5}{DOI}, \href{https://arxiv.org/abs/1907.06459}{arXiv:1907.06459}.
\bibitem{ap} M. Aizenman and R. Peled, \emph{A power-law upper bound on the correlations in the 2D random field Ising model}, Comm. Math. Phys. \textbf{372} (2019), 865--892. \href{https://doi.org/10.1007/s00220-019-03450-3}{DOI}, \href{https://arxiv.org/abs/1808.08351}{arXiv:1808.08351}.
\bibitem{aw} M. Aizenman and J. Wehr, \emph{Rounding effects of quenched randomness on first-order phase transitions}, Comm. Math. Phys. \textbf{130} (1990), 489--528. \href{https://doi.org/10.1007/BF02096933}{DOI}.
\bibitem{dhp} P. Dario, M. Harel, and R. Peled, \emph{Quantitative disorder effects in low-dimensional spin systems}, Comm. Math. Phys. \textbf{405} (2024), Article 212. \href{https://doi.org/10.1007/s00220-024-05081-9}{DOI}, \href{https://arxiv.org/abs/2101.01711}{arXiv:2101.01711}.
\bibitem{dx} J. Ding and J. Xia, \emph{Exponential decay of correlations in the two-dimensional random field Ising model}, Invent. Math. \textbf{224} (2021), 999--1045. \href{https://doi.org/10.1007/s00222-020-01024-y}{DOI}, \href{https://arxiv.org/abs/1905.05651}{arXiv:1905.05651}.
\end{thebibliography}
}
\end{document}